\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Unramified Extensions of Imaginary Quadratic Fields with Galois Group 2.A7},pdfauthor={C. L. Berg}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\e}{\varepsilon}

\title{Unramified Extensions of Imaginary Quadratic Fields\texorpdfstring{\\}{ } with Galois Group \texorpdfstring{$2.A_7$}{2.A7}}
\author{C. L. Berg\\\small Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We address the case $n=7$ of the unramified inverse Galois problem left open by Joachim K\"onig. We construct infinitely many imaginary quadratic number fields admitting an everywhere unramified Galois extension with group $2.A_7$. Using established techniques from Galois theory, central embedding problems and algebraic number theory, we introduce an auxiliary quadratic character that compensates for the distinct lifting obstructions of single and triple transpositions. An explicit quadratic norm construction controls the discriminant primes, and Schur's theorem establishes infinitude without assuming Bunyakovsky's conjecture.
\end{abstract}

\section{Introduction}
The unramified inverse Galois problem asks whether every finite group is the Galois group of an everywhere unramified extension of a quadratic number field. A stronger version asks for infinitely many distinct quadratic base fields for each finite group. Here unramifiedness includes the archimedean places.

K\"onig \cite{Konig2026} establishes the infinitude assertion for various double covers $2.A_n$, and identifies the case $n=7$ as open in Section~4. The earlier argument in \cite{Konig2023} was corrected in \cite{KonigErratum}: the lifts of single and triple transpositions cannot both have order two in the same stem double cover of $S_7$. Kim and K\"onig \cite{KimKonig2025} give a conditional infinitude result and an explicit individual quadratic field for $2.A_7$ in their Table~1. The present construction addresses infinitude without a hypothesis on prime values of a polynomial.

\begin{theorem}\label{thm:main}
There exist infinitely many pairwise distinct imaginary quadratic fields $K$ for which there is a finite everywhere unramified Galois extension $L/K$ with
\[
\Gal(L/K)\cong 2.A_7.
\]
\end{theorem}

The obstruction in the usual double cover of $S_7$ is that the lifts of a single transposition and of a product of three disjoint transpositions have different orders. We retain both inertia types and introduce a complementary binary character to cancel their distinct lifting defects. This character also compensates for the commutator with local Frobenius. Restricting to the even-permutation subgroup then allows the auxiliary factor to be removed.

\section{A complementary central extension}
Let $\widetilde S=2.S_7^+$ be the double cover of $S_7$ in which a transposition lifts to an involution, and let $z$ denote its central element of order two. Write $\pi:\widetilde S\to S_7$ for the projection, and use $\e(g)\in\F_2$ for the additive sign of a permutation $g$ or of its lift.

On the set $W=\widetilde S\times\F_2$ define
\begin{equation}\label{eq:W}
(u,b)(v,c)=(uvz^{b\e(v)},b+c).
\end{equation}
All binary exponents and second coordinates are taken in $\F_2$. Since $z$ is central and $\e(z)=0$, the two possible associations of three factors give
\begin{align*}
 ((u,b)(v,c))(w,d)
 &=\bigl(uvwz^{b\e(v)+(b+c)\e(w)},b+c+d\bigr),\\
 (u,b)((v,c)(w,d))
 &=\bigl(uvwz^{c\e(w)+b\e(vw)},b+c+d\bigr).
\end{align*}
The central exponents agree because
\[
 b\e(v)+(b+c)\e(w)=c\e(w)+b(\e(v)+\e(w)).
\]
The identity is $(1,0)$. The inverse of $(u,b)$ is $(u^{-1}z^{b\e(u)},b)$: multiplying in either order gives central exponent $b\e(u)+b\e(u)=0$ and second coordinate $b+b=0$. Thus $W$ is a group. Projection onto $(\pi(u),b)$ is a surjective homomorphism whose kernel is precisely $\{(1,0),(z,0)\}$, and both elements of this kernel commute with every element of $W$. We obtain a central extension
\begin{equation}\label{eq:extension}
1\longrightarrow \langle(z,0)\rangle\longrightarrow W
\longrightarrow S_7\times\F_2\longrightarrow1,
\end{equation}
where $(u,b)\mapsto(\pi(u),b)$. Its restriction to $A_7\times\{0\}$ is the nonsplit double cover $2.A_7$. For $u,v$ lying over even permutations, $\e(v)=0$ in \eqref{eq:W}; hence the coupling factor is $z^0=1$. The preimage of $A_7\times\F_2$ has ordinary direct-product multiplication:
\begin{equation}\label{eq:even}
W^{\mathrm{ev}}\cong 2.A_7\times\F_2.
\end{equation}

We record the commutator calculation needed below. Use the real Clifford algebra of the Euclidean permutation representation $\mathbb R^7$, with the convention $x^2=\|x\|^2$ for vectors. The preimage of $S_7$ under the pin covering is $\widetilde S$; a transposition $(ij)$ has lift $(e_i-e_j)/\sqrt2$. The preimage of $A_7$ is the double cover $2.A_7$, as in the standard description of the covering groups \cite{HoffmanHumphreys}. It is nonsplit: a lift of a double transposition is a product $a_1a_2$ of orthogonal unit vectors, with $(a_1a_2)^2=-a_1^2a_2^2=-1=z$. Both lifts thus have order four, whereas a homomorphic section would have to map the involution to an involution.

\begin{lemma}\label{lem:comm}
Suppose $\tau$ is a product of $r$ disjoint transpositions, $g\in C_{S_7}(\tau)$, and $V_-$ is the $(-1)$-eigenspace of $\tau$ in the permutation representation. Define $\delta_-(g)\in\F_2$ by $\det(g|_{V_-})=(-1)^{\delta_-(g)}$. If $U=(u,b)$ lifts $(\tau,b)$ and $V=(v,c)$ lifts $(g,c)$ in $W$, then
\begin{align}
 U^2&=(z^{\binom r2+b\e(\tau)},0),\label{eq:square}\\
 VUV^{-1}U^{-1}&=(z^{r\e(g)+\delta_-(g)+c\e(\tau)+b\e(g)},0).\label{eq:comm}
\end{align}
\end{lemma}
\begin{proof}
Write $\tau=(i_1\ j_1)\cdots(i_r\ j_r)$, where all $2r$ indices are distinct. Set
\[
 a_j=\frac{e_{i_j}-e_{j_j}}{\sqrt2}\quad(1\le j\le r),
 \qquad u=a_1\cdots a_r.
\]
These vectors form an orthonormal basis of $V_-$. Each vector lifts the reflection interchanging its two coordinates, and therefore $u$ lifts $\tau$. The Clifford relations are
\[
 a_i^2=1,\qquad a_ia_j=-a_ja_i\quad(i\ne j).
\]
In the product $(a_1\cdots a_r)(a_1\cdots a_r)$, moving the second $a_1$ left past $r-1$ vectors, the second $a_2$ past $r-2$ vectors, and so on, gives
\begin{align*}
 u^2&=(-1)^{(r-1)+(r-2)+\cdots+1}\prod_{i=1}^r a_i^2\\
 &=(-1)^{r(r-1)/2}=z^{\binom r2}.
\end{align*}
The other lift $zu$ has the same square. Since $\e(\tau)=r\bmod 2$, the multiplication in $W$ gives
\begin{align*}
 U^2&=(u,b)(u,b)\\
 &=(u^2z^{b\e(\tau)},b+b)\\
 &=(z^{\binom r2+b\e(\tau)},0).
\end{align*}
This proves \eqref{eq:square}.

For a unit vector $a$, the corresponding reflection acts on a vector $x$ by $x\mapsto-axa^{-1}$. Consequently, for a lift $v$ of $g$ the twisted adjoint action gives
\[
 g(x)=(-1)^{\e(g)}vxv^{-1},
 \qquad vxv^{-1}=(-1)^{\e(g)}g(x).
\]
Since $g\tau=\tau g$, for $x\in V_-$ we have $\tau g(x)=g\tau(x)=-g(x)$; hence $g(V_-)=V_-$. The vectors $g(a_1),\ldots,g(a_r)$ form an orthonormal basis of this space. Their Clifford product equals their exterior product in degree $r$, because the vectors are pairwise orthogonal. The change-of-basis rule for the top exterior power gives
\[
 g(a_1)\cdots g(a_r)=\det(g|_{V_-})a_1\cdots a_r
 =(-1)^{\delta_-(g)}u.
\]
We thus obtain, retaining each sign,
\begin{align*}
 vuv^{-1}
 &=\prod_{j=1}^r(va_jv^{-1})\\
 &=(-1)^{r\e(g)}\prod_{j=1}^r g(a_j)\\
 &=z^{r\e(g)+\delta_-(g)}u.
\end{align*}
Put $j=r\e(g)+\delta_-(g)$. Then $vu=z^juv$, and
\begin{align*}
 VU&=(vuz^{c\e(\tau)},c+b)\\
   &=(uvz^{j+c\e(\tau)},b+c),\\
 UV&=(uvz^{b\e(g)},b+c).
\end{align*}
As $z^2=1$, their quotient is
\begin{align*}
 VUV^{-1}U^{-1}&=VU(UV)^{-1}\\
 &=(z^{j+c\e(\tau)+b\e(g)},0).
\end{align*}
Substituting the definition of $j$ proves \eqref{eq:comm}. Multiplication of either lift by the central element $(z,0)$ changes neither its square nor its commutator, so the formula holds for every choice of lifts.
\end{proof}

We will use the following two specializations of the lemma. For $r=1$, write $g$ as a permutation of the transposed pair and a permutation of its five-element complement. Let $\delta_5(g)$ denote the additive sign of the latter. The sign on the pair is $\delta_-(g)$, so $\e(g)=\delta_-(g)+\delta_5(g)$. With $b=0$, the square exponent is $0$, and the commutator exponent is
\begin{align*}
 \e(g)+\delta_-(g)+c
 &=\delta_-(g)+\delta_5(g)+\delta_-(g)+c\\
 &=\delta_5(g)+c.
\end{align*}
For $r=3$, take $b=1$. The square exponent is $\binom32+1=4\equiv0\pmod2$. The commutator exponent is
\[
 3\e(g)+\delta_-(g)+c+\e(g)
 =4\e(g)+\delta_-(g)+c=\delta_-(g)+c.
\]
The two conditions for an order-two inertia lift commuting with a Frobenius lift are consequently $c=\delta_5(g)$ in the first case and $c=\delta_-(g)$ in the second. These are the arithmetic conditions to be arranged.

\section{An arithmetic family of specializations}
Adapting K\"onig's trinomial family \cite[Theorem~2.2]{Konig2026} via $X=3Y$ and $S=7^3t^3/3^7$ when $n=7$, for an integer $t$ put
\begin{equation}\label{eq:poly}
 f_t(X)=X^7-3X^6+343t^3,\qquad P(t)=7^{10}t^3-2^6 3^{13}.
\end{equation}
Writing $c=343t^3$, differentiation gives $f_t'(X)=X^5(7X-18)$. If $\beta_1,\ldots,\beta_7$ are the roots of the monic polynomial $f_t$, their product is $-c$. Also $\prod_i(7\beta_i-18)=-7^7 f_t(18/7)$. Hence
\begin{align*}
 \operatorname{Res}(f_t,f_t')
 &=\prod_{i=1}^7\beta_i^5(7\beta_i-18)\\
 &=(-c)^5\bigl(-7^7f_t(18/7)\bigr)\\
 &=c^5(7^7c-3\cdot18^6).
\end{align*}
Here $7^7f_t(18/7)=18^7-21\cdot18^6+7^7c$, and
\[
 7^7c=7^{10}t^3,\qquad 3\cdot18^6=2^6 3^{13}.
\]
Since $(-1)^{7\cdot6/2}=-1$, the discriminant is
\begin{equation}\label{eq:disc}
 \disc(f_t)=-c^5(7^7c-3\cdot18^6)=-c^5P(t).
\end{equation}
For nonzero $t$ and $P(t)$, this is $-7tP(t)(7^7t^7)^2$. In particular the discriminant squareclass is $-7tP(t)$. The two quadratic characters we shall use are attached to
\[
 K_t=\Q(\sqrt{-7tP(t)}),\qquad J_t=\Q(\sqrt{-7t}).
\]

\begin{lemma}\label{lem:parameter}
There is a nonconstant quadratic polynomial $T\in\mathbb Z[m]$ such that, for every $m\in\mathbb Z$, $t=T(m)$ satisfies
\begin{equation}\label{eq:congs}
 t\equiv1\pmod4,\qquad t\equiv1\pmod3,\qquad t\equiv2\pmod7,
\end{equation}
and, for any prime $p\mid P(t)$ with $v_p(P(t))$ odd,
\begin{equation}\label{eq:split}
 p\notin\{2,3,7\},\qquad \left(\frac{-7}{p}\right)=1.
\end{equation}
\end{lemma}
\begin{proof}
Set $B=2^6 3^{13}/7^{10}$ and let $\alpha^3=B$. If $X^3-B$ were reducible over $\Q$, it would have a rational root $q$. This would give $3v_3(q)=v_3(B)=13$, impossible for the integral valuation $v_3(q)$. Thus $X^3-B$ is irreducible over $\Q$. In $F=\Q(\alpha)$, put
\[
 r=\frac52,\qquad d=r^3-B,\qquad
 w=\alpha^2+r\alpha-\frac{r^2}{2},\qquad
 b=\frac{2rB+r^4/4}{d}.
\]
The square of $w$ satisfies
\begin{align*}
 w^2&=\alpha^4+r^2\alpha^2+\frac{r^4}{4}
       +2r\alpha^3-r^2\alpha^2-r^3\alpha\\
 &=\alpha^4-r^3\alpha+2r\alpha^3+\frac{r^4}{4}\\
 &=(B-r^3)\alpha+2rB+\frac{r^4}{4}\\
 &=-d\alpha+db=d(b-\alpha).
\end{align*}
For $u\in\Q$ and $t=b+7u^2/d$, we therefore have
\begin{equation}\label{eq:norm}
 d(t-\alpha)=d(b-\alpha)+7u^2=w^2+7u^2.
\end{equation}
Put $J_0=\Q(\sqrt{-7})$. Since $[F:\Q]=3$ and $[J_0:\Q]=2$, the degree of their intersection divides both $3$ and $2$. Thus $F\cap J_0=\Q$, and $FJ_0/F$ is quadratic. Its nontrivial automorphism fixes $w$ and sends $\sqrt{-7}$ to $-\sqrt{-7}$. It follows that
\begin{align*}
 \Nm_{FJ_0/F}(w+u\sqrt{-7})
 &=(w+u\sqrt{-7})(w-u\sqrt{-7})\\
 &=w^2+7u^2=d(t-\alpha).
\end{align*}
Since the minimal polynomial of $\alpha$ is $X^3-B$,
\begin{align*}
 \Nm_{F/\Q}(d(t-\alpha))
 &=d^3\Nm_{F/\Q}(t-\alpha)\\
 &=d^3(t^3-B)=\frac{d^3}{7^{10}}P(t).
\end{align*}
By transitivity in the two towers $FJ_0/F/\Q$ and $FJ_0/J_0/\Q$, the two absolute norms are equal. Hence
\begin{equation}\label{eq:norm2}
 P(t)=\frac{7^{10}}{d^3}\Nm_{J_0/\Q}
 \bigl(\Nm_{FJ_0/J_0}(w+u\sqrt{-7})\bigr).
\end{equation}
If a prime $p$ is inert in $J_0$, there is a single prime $\mathfrak p$ over $p$ with residue degree two. For any $a_0\in J_0^\times$, the ideal norm formula (also for fractional ideals) gives
\[
 v_p(\Nm_{J_0/\Q}(a_0))=2v_{\mathfrak p}(a_0)\in2\mathbb Z.
\]
Thus an inert prime at which the rational prefactor in \eqref{eq:norm2} has zero valuation occurs in $P(t)$ only with even valuation.

We now give the rational constants and the integral specialization explicitly. Since $r=5/2$, one has
\begin{align*}
 d&=\frac{125}{8}-\frac{2^6 3^{13}}{7^{10}}\\
 &=\frac{125\cdot7^{10}-8\cdot2^6 3^{13}}{8\cdot7^{10}}\\
 &=\frac{34493112749}{8\cdot7^{10}}.
\end{align*}
Write $D=34493112749$. In the expression for $b$, the numerator $2rB+r^4/4$ equals $5B+625/64$, giving
\begin{align*}
 b&=\frac{5\cdot2^6 3^{13}/7^{10}+625/64}{D/(8\cdot7^{10})}\\
 &=\frac{320\cdot2^6 3^{13}+625\cdot7^{10}}{8D}\\
 &=\frac{209198765665}{8D}.
\end{align*}
With $c_0=209198765665$ and $a=7^{11}=1977326743$, substitute $u=v/8$ to obtain
\begin{align*}
 t&=b+\frac{7(v/8)^2}{d}\\
 &=\frac{c_0}{8D}+\frac{7v^2}{64}\frac{8\cdot7^{10}}{D}\\
 &=\frac{av^2+c_0}{8D}.
\end{align*}
The rational prefactor in \eqref{eq:norm2} is now explicitly
\begin{equation}\label{eq:prefactor}
 \frac{7^{10}}{d^3}=\frac{7^{10}(8\cdot7^{10})^3}{D^3}
 =\frac{2^9 7^{40}}{D^3}.
\end{equation}
We have $D\equiv1\pmod2$ and $D\equiv4\pmod7$. The identity
\begin{align*}
 5637343858^2+7&=31779645773330324171\\
 &=921333079D
\end{align*}
provides a certificate that every prime dividing $D$ splits in $J_0$: if $p\mid D$, then $p\ne2,7$ and $5637343858^2\equiv-7\pmod p$ is nonzero. Therefore no inert prime outside $\{2,7\}$ has nonzero valuation in \eqref{eq:prefactor}.

For the integral specialization let
\[
 v_0=2430229883751,\qquad v=v_0+96Dm,\qquad m\in\mathbb Z.
\]
The required divisibility of the constant coefficient follows from the exact integer identity
\[
 av_0^2+c_0=8D\cdot42320498924371856526949.
\]
Expanding the square gives
\begin{align*}
 t&=\frac{a(v_0+96Dm)^2+c_0}{8D}\\
 &=1152aD m^2+24av_0m+\frac{av_0^2+c_0}{8D}\\
 &=T(m),
\end{align*}
where
\begin{align*}
 T(m)={}&78571185739674562376064\,m^2\\
 &+115328604978687202871832\,m\\
 &+42320498924371856526949.
\end{align*}
In particular $T\in\mathbb Z[m]$ has degree two. The first two coefficients are divisible by $84$: the factors $1152$ and $24$ are divisible by $12$, and $7\mid a$. For the constant coefficient,
\[
 42320498924371856526949
 =84\cdot503815463385379244368+37.
\]
It follows that $t=T(m)\equiv37\pmod{84}$ for every integer $m$. Reducing this congruence modulo $4,3,7$ gives \eqref{eq:congs}.

Finally, the exceptional primes in $P(t)$ are excluded directly:
\begin{align*}
 P(t)&\equiv t^3\equiv1\pmod2,\\
 P(t)&\equiv t^3\equiv1\pmod3,\\
 P(t)&\equiv-2^6 3^{13}\equiv-1\cdot3\equiv4\pmod7.
\end{align*}
Thus $\gcd(P(t),42)=1$. Also $P(t)$ is nonzero since $t^3=B$ has no rational solution. For any prime $p$ dividing $P(t)$ with odd valuation, $p\notin\{2,3,7\}$. If such a prime were inert in $J_0$, the prefactor \eqref{eq:prefactor} would have valuation zero and the norm in \eqref{eq:norm2} would have even valuation, a contradiction. Hence $p$ splits in $J_0$, which is exactly $(-7/p)=1$. This proves \eqref{eq:split}.
\end{proof}

\section{Local splitting fields and inertia}
Fix a positive integer $t$ from Lemma~\ref{lem:parameter}, sufficiently large that $P(t)>0$, and suppose $P(t)$ is not a square. Let $E_t$ be the splitting field of $f_t$.

\begin{lemma}\label{lem:Sn}
The extension $E_t/\Q$ has group $S_7$. Its quadratic subfield is $K_t$, and $E_tJ_t/\Q$ has group $S_7\times\F_2$.
\end{lemma}
\begin{proof}
Modulo two the polynomial is $h=X^7+X^6+1$. In $\F_2[X]/(h)$ we have $X^7=X^6+1$ and, by multiplication by $X$, $X^8=X^6+X+1$. More generally, for $j\ge7$ we have $X^j=X^{j-1}+X^{j-7}$. In characteristic two $(a+b)^2=a^2+b^2$. To make the successive reductions explicit, write $R_i$ for the remainder of $X^i$ modulo $h$. Then $R_7=X^6+1$ and the recurrence $R_i=R_{i-1}+R_{i-7}$ yields
\begin{align*}
 R_8&=X^6+X+1,\\
 R_9&=X^6+X^2+X+1,\\
 R_{10}&=X^6+X^3+X^2+X+1,\\
 R_{11}&=X^6+X^4+X^3+X^2+X+1,\\
 R_{12}&=X^6+X^5+X^4+X^3+X^2+X+1.
\end{align*}
The remainders for the powers $X^{2^j}$, $j=1,\ldots,7$, now follow by squaring and replacing powers by these remainders, with every equality below in $\F_2[X]/(h)$:
\begin{align*}
 X^2&=X^2,\qquad X^4=(X^2)^2,\\
 X^8&=R_8=X^6+X+1,\\
 X^{16}&=(X^6+X+1)^2\\
 &=R_{12}+X^2+1\\
 &=X^6+X^5+X^4+X^3+X,\\
 X^{32}&=(X^6+X^5+X^4+X^3+X)^2\\
 &=R_{12}+R_{10}+R_8+X^6+X^2\\
 &=X^5+X^4+X^2+X+1,\\
 X^{64}&=(X^5+X^4+X^2+X+1)^2\\
 &=R_{10}+R_8+X^4+X^2+1\\
 &=X^4+X^3+1,\\
 X^{128}&=(X^4+X^3+1)^2\\
 &=R_8+X^6+1=X.
\end{align*}
The last identity says $h\mid X^{2^7}-X$. The latter polynomial is separable and is the product of the monic irreducibles over $\F_2$ whose degrees divide seven. Thus every irreducible factor of $h$ has degree one or seven. Since $h(0)=h(1)=1$, there is no degree-one factor. As $\deg h=7$, $h$ is irreducible. Reduction modulo two of the monic integral polynomial $f_t$ therefore proves its irreducibility over $\Q$. The group of $E_t/\Q$ is transitive of prime degree and therefore primitive.

Since $P(t)>0$ is not a square, some $p$ has $v_p(P(t))$ odd. By Lemma~\ref{lem:parameter}, $p\nmid42$, and $p\nmid t$ by \eqref{eq:poly}. As shown in Lemma~\ref{lem:P} below, inertia at $p$ is generated by a transposition. A primitive permutation group containing a transposition is $S_7$: the graph whose edges are the conjugates of that transposition has components forming blocks; primitivity forces it to be connected, and edge transpositions of a connected graph generate $S_7$.

The unique quadratic subfield is given by the discriminant squareclass \eqref{eq:disc}. Since $t>0$ and $P(t)>0$, both $K_t$ and $J_t$ are imaginary quadratic. The quotient of their defining squareclasses is $P(t)$, which is not a square; hence $J_t\ne K_t$. If $J_t$ were contained in $E_t$, it would be the unique quadratic subfield $K_t$ of the $S_7$-extension, a contradiction. Thus $E_t\cap J_t=\Q$. Since both extensions are Galois, restriction gives $\Gal(E_tJ_t/\Q)\cong S_7\times\F_2$.
\end{proof}

In the following local calculations the two factors of $\Gal(E_tJ_t/\Q)$ are the permutation action on the roots of $f_t$ and the additive quadratic character of $J_t$. The inertia and Frobenius components are denoted $(\tau,b)$ and $(g,c)$ respectively.

\begin{lemma}\label{lem:P}
Let $p\mid P(t)$. If $v_p(P(t))$ is even, $E_tJ_t/\Q$ is unramified at $p$. If it is odd, inertia is generated by $(\tau,0)$, where $\tau$ is a single transposition. In the odd-valuation case, for every local decomposition element $(g,c)$, the additive sign of the permutation on the other five roots equals $c$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:parameter}, $p\nmid42$ (the proof of that lemma excludes these primes for all valuations). If $p\mid t$, then $P(t)\equiv-2^6 3^{13}\not\equiv0\pmod p$, a contradiction. Hence $p\nmid42t$; in particular $p\nmid7t$. Since $p\ne7$ by Lemma~\ref{lem:parameter}, the integer $7^7$ is invertible in $\F_p$. Also $p\ne2,3$, so $3\cdot18^6$ is invertible in $\F_p$. The derivative of $f_t$ vanishes only at $0$ and $18/7$ in the residue field, and the first is not a root because $343t^3$ is a unit. At $18/7$ the polynomial has value $P(t)/7^7$, so it is a root modulo $p$. In the residue field, $343t^3=3\cdot18^6/7^7$. Substituting $X=(18/7)Y$ gives
\begin{align*}
 \frac{7^7}{3\cdot18^6} f_t((18/7)Y)
 &\equiv 6Y^7-7Y^6+1\pmod p.
\end{align*}
The factor remaining after removing $(Y-1)^2$ is
\[
 G(Y)=1+2Y+3Y^2+4Y^3+5Y^4+6Y^5,
\]
since $6Y^7-7Y^6+1=(Y-1)^2G(Y)$. We have $G(1)=21$ and
\[
 \disc(G)=2^4 3^3 7^4.
\]
To derive the discriminant, differentiate the polynomial identity over $\Q$:
\[
 42Y^5(Y-1)=2(Y-1)G(Y)+(Y-1)^2G'(Y).
\]
At each root $y_i$ of $G$, the value $y_i-1$ is nonzero because $G(1)=21$. Thus $G'(y_i)=42y_i^5/(y_i-1)$. Since $G$ has degree five, leading coefficient $6$, and constant coefficient $1$,
\begin{align*}
 \prod_{i=1}^5 y_i&=-\frac16,\\
 \prod_{i=1}^5(y_i-1)&=-\frac{G(1)}6=-\frac{21}{6}.
\end{align*}
Consequently,
\begin{align*}
 \disc(G)&=(-1)^{5\cdot4/2}6^{5-2}\prod_{i=1}^5 G'(y_i)\\
 &=6^3\,42^5\,\frac{(-1/6)^5}{-21/6}\\
 &=\frac{42^5}{6\cdot21}=2^4 3^3 7^4.
\end{align*}
The product also proves that the roots of $G$ are simple in characteristic zero. Since $p\nmid42$, the degree-five factor is separable and coprime to $(Y-1)^2$ modulo $p$.

Hensel factorization in the original variable gives $f_t=F_2F_5$ in $\mathbb Z_p[X]$, where $F_2,F_5$ are monic of degrees two and five. Their reductions are coprime and the reduction of $F_5$ is separable. Thus $\operatorname{Res}(F_2,F_5)$ and $\disc(F_5)$ are units. The roots of $F_5$ lift uniquely from a finite residue-field extension, so its splitting field is unramified. Using
\[
 \disc(f_t)=\disc(F_2)\disc(F_5)\operatorname{Res}(F_2,F_5)^2
\]
and \eqref{eq:disc}, we obtain
\begin{align*}
 v_p(\disc(F_2))&=v_p(\disc(f_t))\\
 &=5v_p(343t^3)+v_p(P(t))=v_p(P(t)).
\end{align*}
If $F_2=X^2+a_2X+b_2$, its splitting field is $\Q_p(\sqrt{a_2^2-4b_2})$. For an odd prime $p$, a quadratic squareclass represented by $p^j u$ with $u\in\mathbb Z_p^\times$ is unramified (possibly trivial) when $j$ is even, and ramified of index two when $j$ is odd. This follows by removing the square part $p^{2\lfloor j/2\rfloor}$: a unit squareclass is split or unramified by Hensel lifting, while a square root of $pu$ has valuation $1/2$. The auxiliary squareclass $-7t$ is a unit at $p$. Thus the entire compositum is unramified for even discriminant valuation; for odd valuation its inertia exchanges the two roots of $F_2$, fixes the five roots of $F_5$ and acts trivially on $J_t$.

For odd valuation, let $g$ be an arithmetic Frobenius lift. Its permutation on the five roots reduces to the permutation of the roots of $G$ induced by $x\mapsto x^p$. The Vandermonde product on the five roots is multiplied by the sign of that permutation; its square differs from $\disc(G)$ by the square of a power of $6$. Thus the sign of this permutation is the quadratic character of $\disc(G)$, namely $(3/p)$. From $P(t)\equiv0\pmod p$ we get
\begin{align*}
 7^{10}t^3&\equiv2^6 3^{13}\pmod p,\\
 \left(\frac{7}{p}\right)^{10}\left(\frac{t}{p}\right)^3
 &=\left(\frac{2}{p}\right)^6\left(\frac{3}{p}\right)^{13},\\
 \left(\frac{t}{p}\right)&=\left(\frac{3}{p}\right).
\end{align*}
By \eqref{eq:split}, $(-7/p)=1$, and hence
\[
 \left(\frac{-7t}{p}\right)=\left(\frac{3}{p}\right).
\]
The two characters agree on Frobenius and both vanish on inertia. This proves the assertion for every decomposition element in the odd-valuation case. When the valuation is even, only unramifiedness is needed; no equality of these characters is asserted.
\end{proof}

\begin{lemma}\label{lem:t}
Let $p\mid7t$ and $e=v_p(7t)$. If $e$ is even, $E_tJ_t/\Q$ is unramified at $p$. If $e$ is odd, inertia is generated by $(\tau,1)$ with $\tau$ a triple transposition. For every local decomposition element $(g,c)$ in the latter case,
\[
 (-1)^c=\det(g|_{V_-}),
\]
where $V_-$ is the negative eigenspace of $\tau$ in the permutation representation.
\end{lemma}
\begin{proof}
The congruences \eqref{eq:congs} ensure $p\ne2,3$. Write $A=(7t)^3/3$ and choose $\xi$ with $\xi^6=A$. In the splitting field of $X^6-A$, the change $X=\xi Y$ gives
\[
 f_t(\xi Y)=3A\bigl(1-Y^6+(\xi/3)Y^7\bigr).
\]
Indeed, $\xi^7=\xi A$ and $(7t)^3=3A$, so that $f_t(\xi Y)=\xi A Y^7-3AY^6+3A$. Since $p\ne3$, $v_p(A)=3e$ and $v_p(\xi)=v_p(A)/6=e/2>0$. Reduction of $f_t(\xi Y)/(3A)$ therefore gives $1-Y^6$. Its derivative $-6Y^5$ is nonzero at every root because $p\nmid6$. The six simple roots of $1-Y^6$ in the residue field lift uniquely to roots of the displayed expression. More explicitly, for every root $x_i$ of $X^6-A$ there is a unique root $r_i$ of $f_t$ with $v_p(r_i-x_i)>e/2$, by applying Hensel's lemma after scaling by $x_i$. These six neighborhoods are disjoint because the sixth roots of unity have distinct reductions. The seventh root is the unique lift near $3$, which lies in $\Q_p$: modulo $p$, $f_t(X)=X^6(X-3)$, and the derivative at $3$ is $3^6\not\equiv0\pmod p$. The six other roots all have positive valuation, so they are distinct from this unit root.

This correspondence is equivariant for the absolute Galois group of $\Q_p$: uniqueness in each neighborhood implies that the image of $r_i$ is the root associated to the image of $x_i$. It identifies the two splitting-field actions on the six small roots. In particular, the local splitting fields coincide (their Galois action kernels agree).

The field generated by the sixth roots of unity is unramified, because $p\nmid6$. Write $A=p^{3e}u_p$ with $u_p\in\mathbb Z_p^\times$. Over the maximal unramified extension $\Q_p^{\mathrm{nr}}$, the residue field is algebraically closed, and $Z^6-u_p$ has a simple root in that field. Hensel lifting, in a sufficiently large finite unramified extension, gives a sixth root $\eta$ of $u_p$. A sixth root of $A$ is then
\[
 \xi=p^{e/2}\eta.
\]
If $e$ is even this lies in $\Q_p^{\mathrm{nr}}$; if $e$ is odd it lies in $\Q_p^{\mathrm{nr}}(\sqrt p)$ but not in $\Q_p^{\mathrm{nr}}$, since its valuation is a half-integer. Thus adjoining the sixth roots gives ramification index one in the even case and exactly two in the odd case. In the latter case the nontrivial inertia element sends each root $x$ to $-x$, and therefore acts on the six roots as three transpositions. The auxiliary character of $J_t$ is ramified exactly when $e$ is odd. Since $p$ is odd, both extensions are tame; the inertia group of their compositum is cyclic and injects into the product of the two inertia groups. When both have order two, it must therefore have order two and project nontrivially to each. This proves the assertions about inertia.

In the odd case, choose one root $x_i$ in each of the three opposite pairs, and let $y_i=x_i^2$. The $y_i$ are the roots of $Y^3-A$. Define
\[
 \Delta_-=x_1x_2x_3\prod_{1\le i<j\le3}(y_i-y_j).
\]
Every decomposition element permutes the opposite pairs and may interchange the members of each pair, since the matching of roots is Galois equivariant. For such an element $g$, write
\[
 g(x_i)=s_i x_{\sigma(i)},\qquad s_i\in\{1,-1\},\quad \sigma\in S_3.
\]
Then $g(y_i)=y_{\sigma(i)}$. The product of the three $x_i$ is multiplied by $\prod_i s_i$, while the Vandermonde product of the $y_i$ is multiplied by $\sgn(\sigma)$. Hence
\[
 g(\Delta_-)=\left(\prod_i s_i\right)\sgn(\sigma)\Delta_-.
\]
On the basis of normalized coordinate differences within the three opposite pairs, the linear action of $g$ sends the $i$th basis vector to $s_i$ times the $\sigma(i)$th basis vector. The determinant of this signed permutation matrix is $\sgn(\sigma)\prod_i s_i$. Thus $g(\Delta_-)/\Delta_-=\det(g|_{V_-})$.

For the cubic $Y^3-A$, the product of the roots is $A$, and its discriminant is
\[
 (-1)^3\prod_{i=1}^3(3y_i^2)=-27A^2.
\]
It follows that
\begin{align*}
 \Delta_-^2&=\left(\prod_i x_i^2\right)\prod_{i<j}(y_i-y_j)^2\\
 &=A\,\disc(Y^3-A)\\
 &=-27A^3=(-3A)(3A)^2\\
 &=(-7t)(7t)^2(3A)^2.
\end{align*}
In particular $\Delta_-/((7t)(3A))$ is a square root of $-7t$ in the local splitting field. Its Galois character is precisely that of $J_t$. The determinant identity follows.
\end{proof}

\paragraph{The prime $7$ explicitly.}
The general argument applies to $p=7$, but its local decomposition group can also be described exactly. By \eqref{eq:congs}, $7\nmid t$ and $v_7(7t)=1$. Put $\lambda=\sqrt{-7t}$, so $\lambda^2=-7t$ and $\lambda^6=-(7t)^3$. Then
\begin{align*}
 f_t(\lambda Y)&=\lambda^7Y^7-3\lambda^6Y^6+(7t)^3\\
 &=(7t)^3\bigl(1+3Y^6-\lambda Y^7\bigr).
\end{align*}
Over the ramified quadratic field $\Q_7(\lambda)$, reduction of the last factor gives $1+3Y^6$. Its roots satisfy $Y^6=-1/3=2$ in $\F_7$. Moreover,
\[
 Y^6-2=(Y^3-3)(Y^3+3)\quad\text{in }\F_7[Y],
\]
since $9\equiv2\pmod7$. The cubes in $\F_7$ are $0,1,-1$, so neither $3$ nor $-3$ is a cube. Both cubic factors are irreducible and separable, and their roots lie in $\F_{7^3}$. Let $U_3/\Q_7$ denote the unramified extension of degree three. Hensel's lemma lifts all six roots to $\Q_7(\lambda)U_3$ after the substitution $X=\lambda Y$; the seventh root is already rational over $\Q_7$. Thus the local splitting field of $E_t$ is contained in $\Q_7(\lambda)U_3$.

Conversely, the square-root identity at the end of Lemma~\ref{lem:t} shows that this splitting field contains $\lambda$. For each small root $r_i$ the unit $r_i/\lambda$ belongs to that field and its reduction has degree three over $\F_7$, by the irreducibility of the two cubics. Its residue degree is therefore divisible by three. The containing field has degree six, ramification index two and residue degree three; the two divisibility conditions show that equality holds. Hence the local splitting field of the compositum $E_tJ_t$ is exactly
\[
 \Q_7(\sqrt{-7t})U_3.
\]
The ramified quadratic and unramified cubic factors have trivial intersection, and both are Galois. The decomposition group at $7$ is therefore $C_2\times C_3$, with inertia the $C_2$ factor. Its generator acts as a triple transposition and has auxiliary component $b=1$. A Frobenius lift can be chosen to fix $\lambda$ and to generate the $C_3$ factor. Its auxiliary component is $c=0$ and its determinant on $V_-$ is $+1$, because the determinant character is trivial on a group of order three. Lemma~\ref{lem:comm} gives square exponent $3+1=4$ and commutator exponent $\delta_-(g)+c=0$. Thus the exceptional prime $7$ satisfies both local lifting conditions explicitly.

\begin{lemma}\label{lem:other}
All finite primes outside those dividing $7tP(t)$ are unramified in $E_tJ_t/\Q$. At the real place, complex conjugation acts by a triple transposition and the nontrivial auxiliary character.
\end{lemma}
\begin{proof}
By \eqref{eq:disc}, any prime dividing the polynomial discriminant of $f_t$ divides $7tP(t)$. At every prime not dividing this product, its reduction is separable and the roots lift into an unramified local extension. For clarity the primes $2$ and $3$ are checked separately. At $2$ the reduction is $X^7+X^6+1$ and is separable by Lemma~\ref{lem:Sn}. At $3$ we have $f_t(X)\equiv X^7+t^3$, with derivative $X^6$. Since $t\equiv1\pmod3$, the value at $X=0$ is nonzero, proving separability at $3$.

The quadratic field $J_t$ is defined by the odd integer $-7t\equiv1\pmod4$. If $-7t=q_0 s_0^2$ with $q_0$ squarefree, then $s_0$ is odd and $q_0\equiv1\pmod4$. Its field discriminant is therefore $q_0$, so it is unramified at two. Its other ramified primes divide $7t$; in particular three is unramified because $3\nmid7t$. The ramification at seven was treated in Lemma~\ref{lem:t} and in the explicit calculation following it. This accounts for every finite prime.

At infinity,
\[
 f_t(0)=(7t)^3>0,\qquad f_t(18/7)=P(t)/7^7>0.
\]
The derivative $X^5(7X-18)$ is positive for $X<0$, negative on $(0,18/7)$ and positive for $X>18/7$. Since $f_t(X)\to-\infty$ as $X\to-\infty$, there is exactly one negative real root. Both nonnegative local extrema have positive values, so there are no nonnegative roots. The remaining six roots form three complex conjugate pairs, giving the stated triple transposition. Since $t>0$, $J_t$ is imaginary and complex conjugation acts nontrivially on it.
\end{proof}

\section{Local and global embedding}
\begin{proposition}\label{prop:lift}
For $t$ as in Section~4, there is a Galois extension $M_t/\Q$ with group $W$, containing $E_tJ_t$ and realizing \eqref{eq:extension}, such that $M_t/K_t$ is everywhere unramified.
\end{proposition}
\begin{proof}
Let $\rho:G_{\Q}\to S_7\times\F_2$ be the quotient homomorphism for $E_tJ_t/\Q$. Following the local-to-global strategy of K\"onig \cite[Proposition~2.1]{Konig2026}, we construct local lifts to our group $W$ preserving inertia orders.

\paragraph{Step 1. Local lifts.}
At a finite prime unramified in $E_tJ_t$, the quotient map is trivial on inertia and factors through the unramified Galois group $\widehat{\mathbb Z}$. Choose any lift in $W$ of the image of arithmetic Frobenius. Sending $1\in\widehat{\mathbb Z}$ to this lift defines a continuous homomorphism, since the element has finite order, and supplies an unramified solution of the local embedding problem.

At a ramified prime, Lemmas~\ref{lem:P} and \ref{lem:t} show that the prime is odd and inertia has order two. In particular, this applies also at $p=7$; Lemma~\ref{lem:other} excludes ramification at $2$ and $3$. Since $\gcd(2,p)=1$, the wild inertia group, which is pro-$p$, has trivial image under $\rho|_{G_{\Q_p}}$. Thus $\rho|_{G_{\Q_p}}$ factors through the tame Galois group of $\Q_p$. This group is the semidirect product of the pro-prime-to-$p$ cyclic inertia group with the procyclic unramified quotient. If $\tau_0$ is a tame inertia generator and $g_0$ is an arithmetic Frobenius, its defining relation is
\[
 g_0\tau_0g_0^{-1}=\tau_0^p.
\]
Choose lifts $U$ of $\rho(\tau_0)$ and $V$ of $\rho(g_0)$ in $W$. If $U^2=1$ and $VU=UV$, then
\[
 VUV^{-1}=U=U^p,
\]
where the last equality follows because $p$ is odd. The order of $U$ is prime to $p$, so the map from tame inertia sending its generator to $U$ is continuous. The map from the procyclic quotient sending its generator to $V$ is continuous because $V$ has finite order. The displayed relation verifies compatibility of the two maps and hence defines a continuous local lift, with inertia of order two. No additional restriction on the order of $V$ is needed, because the unramified quotient is procyclic of infinite order.

The two ramification types are disjoint: if $p\mid7t$ and $p\mid P(t)$, then either $p=7$, excluded by Lemma~\ref{lem:parameter}, or $p\mid t$ and $p\mid2^6 3^{13}$, also excluded. We verify the required square and commutator relations separately at ramified primes.

\emph{Single transposition.} If $p\mid P(t)$ with odd valuation, then $r=1$, $b=0$, and Lemma~\ref{lem:P} gives $c=\delta_5(g)$. Equations~\eqref{eq:square} and \eqref{eq:comm} become
\begin{align*}
 U^2&=(z^0,0)=(1,0),\\
 VUV^{-1}U^{-1}&=(z^{\delta_5(g)+c},0)\\
 &=(z^{2\delta_5(g)},0)=(1,0).
\end{align*}
\emph{Triple transposition.} If $p\mid7t$ with odd valuation, then $r=3$, $b=1$, and Lemma~\ref{lem:t} gives $c=\delta_-(g)$. Thus
\begin{align*}
 U^2&=(z^{3+1},0)=(1,0),\\
 VUV^{-1}U^{-1}&=(z^{\delta_-(g)+c},0)\\
 &=(z^{2\delta_-(g)},0)=(1,0).
\end{align*}
This includes $p=7$; primes in either divisibility class with even valuation are handled by the unramified local construction. At the real place, complex conjugation has order two and maps to a triple transposition with $b=1$, by Lemma~\ref{lem:other}. Its lift has square $(z^4,0)=(1,0)$, so it defines a homomorphism from the real absolute Galois group of order two. All places now have local solutions.

\paragraph{Step 2. Vanishing of the global obstruction.}
Write $Z=\langle(z,0)\rangle$ for the central kernel and $B_0=S_7\times\F_2$ for the quotient of $W$. Choose a set-theoretic section $s:B_0\to W$ sending the identity to the identity. Its defect
\[
 c_s(x,y)=s(x)s(y)s(xy)^{-1}\in Z
\]
is a two-cocycle, with trivial action on $Z$. Indeed, associativity of $s(x)s(y)s(w)$ gives
\[
 c_s(x,y)c_s(xy,w)=c_s(y,w)c_s(x,yw).
\]
Pulling back along $\rho$ gives the continuous two-cocycle
\[
 c_\rho(\sigma,\tau)=c_s(\rho(\sigma),\rho(\tau))
\]
on $G_{\Q}$. The pulled-back class is the obstruction to lifting $\rho$. More explicitly, suppose that there is a continuous cochain $a:G_{\Q}\to Z$ such that
\[
 c_\rho(\sigma,\tau)=a(\sigma)a(\tau)a(\sigma\tau)^{-1}.
\]
Then
\[
 \widetilde\rho(\sigma)=a(\sigma)^{-1}s(\rho(\sigma))
\]
is a continuous homomorphism lifting $\rho$: multiplication of its values at $\sigma,\tau$ cancels $a(\sigma)a(\tau)$ against the cocycle and yields $a(\sigma\tau)^{-1}s(\rho(\sigma\tau))$. Conversely, any lift expresses $c_\rho$ as such a coboundary.

Identifying $Z$ with $\mu_2$, the Kummer sequence
\[
 1\longrightarrow\mu_2\longrightarrow\overline{\Q}^{\times}
 \xrightarrow{\ x\mapsto x^2\ }\overline{\Q}^{\times}\longrightarrow1
\]
and Hilbert's Theorem 90 give
\[
 H^2(G_{\Q},Z)\cong\ker(2:\operatorname{Br}(\Q)\to\operatorname{Br}(\Q))
 =\operatorname{Br}(\Q)[2].
\]
The same identification holds over the completions and is compatible with restriction. By the Brauer--Hasse--Noether theorem \cite{Neukirch}, the localization map
\[
 \operatorname{Br}(\Q)\longrightarrow\bigoplus_v\operatorname{Br}(\Q_v)
\]
is injective. At each place $v$ the restriction of $c_\rho$ is a coboundary by Step 1. Its global class consequently vanishes, producing the required continuous global lift $\widetilde\rho$.

\paragraph{Step 3. Simultaneous finite-inertia correction.}
The lift from Step 2 need not itself have the desired inertia maps. For each finite prime $p$, denote the chosen lift of Step 1 by $\rho_p^*$. Fix embeddings of the local absolute Galois groups into $G_{\Q}$. Because the two lifts of the local quotient map have equal projections, the element
\[
 \chi_p(\sigma)=\rho_p^*(\sigma)\widetilde\rho(\sigma)^{-1}
\]
lies in $Z$ for every $\sigma\in G_{\Q_p}$. It is a character: using centrality,
\begin{align*}
 \rho_p^*(\sigma\tau)&=\chi_p(\sigma)\widetilde\rho(\sigma)
                         \chi_p(\tau)\widetilde\rho(\tau)\\
 &=\chi_p(\sigma)\chi_p(\tau)\widetilde\rho(\sigma\tau),
\end{align*}
which gives $\chi_p(\sigma\tau)=\chi_p(\sigma)\chi_p(\tau)$. The objective is a single global character $\chi$ with $\chi|_{I_p}=\chi_p|_{I_p}$ at every finite prime, where $I_p$ denotes the absolute inertia group.

For odd $p$, quadratic characters correspond to squareclasses of $\Q_p^\times$. Their restriction to inertia is trivial for even valuation and is the unique nontrivial quadratic inertia character for odd valuation. Only finitely many local corrections are nontrivial on inertia, because $\widetilde\rho$ and the original quotient define finite number field extensions. Put
\[
 S=\{p\text{ odd}:\chi_p|_{I_p}\ne1\},\qquad d_0=\prod_{p\in S}p.
\]
For every odd prime $p$, the valuation of $d_0$ is one if $p\in S$ and zero otherwise. Thus the quadratic character $\chi_{d_0}$ of the squareclass $d_0$ has the desired odd-prime inertia restrictions.

It remains to arrange the restriction at $2$. Over $\Q_2$ every squareclass can be represented uniquely as $(-1)^i2^j5^k$ with $i,j,k\in\{0,1\}$. The squareclass of $5$ gives the unramified quadratic extension: a root of $X^2-X-1$ generates $\Q_2(\sqrt5)$, and the polynomial reduces to the separable irreducible $X^2+X+1$ modulo two. Therefore the quotient of the local squareclass group by the unramified classes is generated freely over $\F_2$ by $-1$ and $2$. The character $\chi_2\chi_{d_0}^{-1}|_{G_{\Q_2}}$ has some class $(-1)^i2^j5^k$. Choose $i,j$ from that class and put
\[
 d_1=(-1)^i2^j d_0,
 \qquad \chi=\chi_{d_1}.
\]
Multiplication of $d_0$ by $(-1)^i2^j$ changes no valuation at odd primes, and at two the remaining discrepancy has squareclass $5^k$ and is unramified. It follows that $\chi|_{I_p}=\chi_p|_{I_p}$ at every finite prime.

Define the corrected global lift by
\[
 \rho^{\dagger}(\sigma)=\chi(\sigma)\widetilde\rho(\sigma),
\]
using the identification of the character's values with $Z$. Centrality makes this a continuous homomorphism, and its projection is still $\rho$. For every $\sigma\in I_p$,
\[
 \rho^{\dagger}(\sigma)=\chi_p(\sigma)\widetilde\rho(\sigma)=\rho_p^*(\sigma).
\]
Thus the corrected lift realizes the specified inertia maps simultaneously at all finite primes. No prescribed twist at the real place is necessary, because the ultimate base field $K_t$ is imaginary.

\paragraph{Step 4. Properness and unramifiedness.}
The image $H$ of $\rho^{\dagger}$ projects onto $B_0=S_7\times\F_2$ by Lemma~\ref{lem:Sn}. Its intersection with $Z$ is either trivial or all of $Z$. In the first case projection restricts to an isomorphism $H\to B_0$, whose inverse would split \eqref{eq:extension}. Its restriction to $A_7\times\{0\}$ would then split the double cover $2.A_7$, a contradiction. Hence $H\cap Z=Z$, and the surjection onto $B_0$ implies
\[
 |H|=|Z|\,|B_0|=|W|.
\]
Thus $H=W$. Let $M_t$ be the fixed field of $\ker\rho^{\dagger}$; it is a finite Galois extension of $\Q$ with group $W$, containing $E_tJ_t$.

The field $K_t$ is the fixed field of the preimage of $A_7\times\F_2$ under the quotient map. In particular $\Gal(M_t/K_t)=W^{\mathrm{ev}}$. At a finite prime unramified in $E_tJ_t$, the corrected local inertia map is trivial. At any ramified finite prime the inertia group $I$ of $M_t/\Q$ has order two and its nonidentity element projects to a single or triple transposition, in either case an odd permutation. Therefore
\[
 I\cap W^{\mathrm{ev}}=\{1\}.
\]
For a prime of $M_t$ above the rational prime under consideration, the inertia group over its restriction to $K_t$ is precisely this intersection. Equivalently, the ramification indices in the tower are related by
\[
 e(M_t/\Q)=e(M_t/K_t)e(K_t/\Q),
\]
and $e(M_t/\Q)=e(K_t/\Q)=2$ at a ramified rational prime. Consequently $e(M_t/K_t)=1$ at every finite prime. The field $K_t$ is imaginary quadratic, so every archimedean place is complex and there is no possible archimedean ramification. This proves the proposition.
\end{proof}

\section{Descent and infinitude}
By \eqref{eq:even}, the subgroup $\Gal(M_t/K_t)$ is isomorphic to $2.A_7\times\F_2$. Inside it, let $U_0=\{1\}\times\F_2$. This is a normal subgroup of $\Gal(M_t/K_t)$, being the kernel of the projection $(u,b)\mapsto u$ onto $2.A_7$. Set $L_t=M_t^{U_0}$. The Galois correspondence gives
\begin{align*}
 \Gal(L_t/K_t)&\cong \Gal(M_t/K_t)/U_0\\
 &\cong (2.A_7\times\F_2)/(\{1\}\times\F_2)\\
 &\cong2.A_7.
\end{align*}
In particular $[L_t:K_t]=2|A_7|=7!=5040$. This quotient is taken over $K_t$; it does not require $U_0$ to be normal in $W$ or $L_t/\Q$ to be Galois. Since $M_t/K_t$ is everywhere unramified, multiplicativity of ramification indices gives $e(L_t/K_t)=1$ at every finite prime, and the base field is imaginary. In particular the relative discriminant ideal is $\mathfrak d_{L_t/K_t}=\mathcal O_{K_t}$. Thus the desired extension exists for each parameter $t$ satisfying the conditions of Section~4.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $H(m)=P(T(m))$, where $T$ is the integer quadratic polynomial from Lemma~\ref{lem:parameter}. Because $P$ has degree three and $T$ has degree two, $H$ is an integer polynomial of degree six. We show it is separable. Suppose $H(\beta)=H'(\beta)=0$ for $\beta\in\overline\Q$. The first equality implies $T(\beta)^3=B\ne0$, so $P'(T(\beta))=3\cdot7^{10}T(\beta)^2\ne0$. By the chain rule,
\[
 H'(\beta)=P'(T(\beta))T'(\beta)=0
\]
forces $T'(\beta)=0$. Writing $T(m)=A_2m^2+A_1m+A_0$ with $A_i\in\mathbb Z$ and $A_2\ne0$, we get $\beta=-A_1/(2A_2)\in\Q$. This makes $T(\beta)$ rational, contradicting the irreducibility of $X^3-B$ proved in Lemma~\ref{lem:parameter}. Hence $\gcd(H,H')=1$ in $\Q[m]$, and the discriminant of $H$ is nonzero.

For completeness, $H$ has no integer roots: if $H(m_0)=P(T(m_0))=0$ for some $m_0\in\mathbb Z$, then $T(m_0)\in\mathbb Q$ satisfies $T(m_0)^3=B$, contradicting the irreducibility of $X^3-B$ over $\Q$ proved in Lemma~\ref{lem:parameter}. Thus $H(m_0)\ne0$ for every $m_0\in\mathbb Z$.

Schur's theorem states that a nonconstant integer polynomial has infinitely many prime divisors of its nonzero integer values. We recall its elementary proof here. Suppose instead that all such prime divisors are contained in a finite set $S$. Choose an integer $m_0$ with $h_0=H(m_0)\ne0$ and put $b_0=\prod_{p\in S}p$. Since the polynomial $H(m_0+X)-h_0$ has zero constant term, there exists $R(X)\in\mathbb Z[X]$ with $H(m_0+X)=h_0+XR(X)$. Substitute $X=h_0b_0j$ and divide by $h_0$:
\[
 \frac{H(m_0+h_0b_0j)}{h_0}=1+b_0jR(h_0b_0j).
\]
This is a nonconstant integer polynomial in $j$, congruent to $1$ modulo each $p\in S$. For sufficiently large $j$ its absolute value is greater than one, so it has a prime divisor $q$. No such divisor belongs to $S$, and $q$ divides the nonzero value $H(m_0+h_0b_0j)$, a contradiction.

Exclude the finitely many primes dividing $42$, the leading coefficient of $H$, or its discriminant. By Schur's theorem, infinitely many prime divisors of values of $H$ remain after these exclusions. For each such prime $p$, choose $m_0\in\mathbb Z$ such that $p\mid H(m_0)$; as just proved, $H(m_0)\ne0$. Since $p$ divides neither the leading coefficient nor the discriminant of $H$, the reduction of $H$ modulo $p$ has degree six and is squarefree. Its root $m_0\bmod p$ is therefore simple, giving $H'(m_0)\not\equiv0\pmod p$. Therefore
\[
 H(m_0+pj)\equiv H(m_0)+pjH'(m_0)\pmod{p^2}.
\]
Put $h_1=H(m_0)/p\in\mathbb Z$. Then
\[
 \frac{H(m_0+pj)}p\equiv h_1+jH'(m_0)\pmod p.
\]
Since $H'(m_0)$ is a unit modulo $p$, exactly one residue class of $j$, namely $-h_1H'(m_0)^{-1}$ modulo $p$, makes the right side zero. Choose any other class. Adding arbitrary positive multiples of $p$ to $j$ preserves this condition, while $m=m_0+pj$ tends to $+\infty$. The leading coefficient of $T$ is positive, so $t=T(m)>0$ and $P(t)>0$ for sufficiently large $m$. For every such choice,
\[
 p\mid P(t),\qquad p^2\nmid P(t),\qquad v_p(P(t))=1.
\]
In particular the positive integer $P(t)$ is not a square and Proposition~\ref{prop:lift} applies.

Moreover $p\nmid7t$, since $p\mid P(t)$ and $p\nmid42$. Hence $v_p(-7tP(t))=1$, and $p$ ramifies in the quadratic field $K_t$. Infinitely many primes can be chosen in this way. A finite set of quadratic fields has only finitely many ramified primes, so the fields $K_t$ cannot form a finite set. The descended extensions $L_t/K_t$ therefore establish the theorem.
\end{proof}

\section{Conclusion}
The construction separates the local lifting obstruction into its square and commutator components. The auxiliary quadratic character cancels both, and the norm identity supplies the needed Frobenius compatibility at the discriminant primes. Global lifting and removal of the auxiliary factor recover the prescribed double cover over the imaginary quadratic field. The argument yields infinitude by controlling prime divisors rather than demanding prime values of the specialization polynomial.

\end{document}